\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,pdftitle={Diffusion from Initial Crossings in the Toda and Defocusing Ablowitz-Ladik Hierarchies},pdfauthor={Jiaxu Wen}]{hyperref}

\begin{document}

\title{Diffusion from Initial Crossings in the Toda and Defocusing Ablowitz--Ladik Hierarchies}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 31 December 2026}

\begin{abstract}
Pairs of initial ballistic fluctuations exhaust normal diffusion of smooth spectral charges in the Toda and defocusing Ablowitz--Ladik hierarchies. We consider Toda thermal product laws at positive inverse temperature and pressure parameter, and rotationally invariant Ablowitz--Ladik products at positive pressure parameter. For each nontrivial fixed polynomial or trigonometric flow, the regular current variance rate is strictly positive for nonconstant smooth normal tests. After subtracting an explicit signed quadratic predictor built from the initial conserved densities, the residual variance vanishes in the volume-first spatial covariance norm. The proof localizes a logarithmic correction at a cut of the Lax matrix, identifies the full invariant projection, and propagates initial pairs using a current identity. In smooth space-time windows at fixed aspect ratio, the same prediction holds in every fixed finite moment norm. For positive variance the limit is a non-Gaussian quadratic form with local covariance. Three disjoint windows can have a positive connected third moment even though their pair covariances vanish.
\end{abstract}

\maketitle

\section{Introduction}

In one-dimensional integrable many-body systems, ballistic transport is governed by conserved charges, while subleading normal diffusion is attributed in generalized hydrodynamics (GHD) to random scattering shifts experienced by quasiparticles moving through thermal fluctuations of other modes~\cite{FF,C,D,K}. Two distinct questions underlie this picture. First, do pairs of initial ballistic fluctuations generate a quadratic lower bound on the Onsager diffusion matrix matching the kinetic two-particle-hole formula? Second, do those initial pairs \emph{exhaust} the entire regular current variance in the microscopic Hilbert space, leaving zero independent diffusive noise?

Establishing exhaustion microscopically requires a sharp upper bound on the full regular current. Even an $O(1)$ displacement error per label---far smaller than diffusive $\sqrt{T}$ broadening---can add coherently across a chain of length $H$ to variance $O(H^2)$, so dividing by $HT$ fails whenever the spatial thermodynamic limit is taken before the observation time (Supplemental Material~\cite{SM}, Sec.~S1). Likewise, invoking higher commuting flows to average away orthogonal noise requires an extra-time independence assumption~\cite{K}, because commutativity alone leaves spectral weight at zero in the added frequencies untouched.

Here we settle this question directly from the microscopic dynamics for two canonical hierarchies of deterministic, interacting classical lattices: the Toda (Jacobi) hierarchy on the real line and the defocusing Ablowitz--Ladik (AL, unitary CMV) hierarchy on the unit circle. In both models, every smooth spectral charge and the lattice stretch are controlled across all positive parameters and every fixed hierarchy flow. In the original volume-first spatial covariance norm, the regular current variance is strictly positive for every nonconstant smooth normal test of a nontrivial flow and is exhausted by an explicit signed predictor constructed exclusively from pairs of initial conserved charges; the residual norm tends to zero in the ordered limits. In a complementary finite space-time window experiment at fixed aspect ratio, the same initial-crossing predictor converges in ordinary probability $L^2$. For a window of positive limiting variance it produces a non-Gaussian law with strictly positive fourth cumulant despite local space-time covariance, providing an observable signature that distinguishes deterministic pair crossings from fresh Gaussian noise of identical covariance. Complete technical proofs are provided in the companion Supplemental Material~\cite{SM} (Secs.~S1--S16, Eqs.~(S1)--(S58)).

\begin{table*}[!t]
\caption{\label{tab:systems}Independent equilibrium variables, stretch, and hierarchy flows. The Gamma parameter $\beta$ is the rate; $F$ specifies the boundary spectral tilt. The coordinate in both models is the chain site.}
\begin{ruledtabular}
\begin{tabular}{llll}
Lattice & Initial variables & Stretch $s_i$ & $F$ and physical example \\
\hline
Toda & $p_i\sim\mathcal{N}(0,\beta^{-1})$, $a_i^2\sim\mathrm{Gamma}(P,\beta)$ & $q_{i+1}-q_i$ & Polynomial; $-x$ \\
Jacobi & $P,\beta>0$ & $=-2\log a_i$ & $\dot p_i=a_{i-1}^2-a_i^2$ \\[3pt]
Defocusing AL & $\arg\alpha_i$ uniform, $1-|\alpha_i|^2\sim\mathrm{Beta}(P,1)$ & $-\log(1-|\alpha_i|^2)$ & Trigonometric; $2\sin\theta$ \\
Unitary CMV & $P>0$ & & $\dot\alpha_i=i(1-|\alpha_i|^2)(\alpha_{i-1}+\alpha_{i+1})$
\end{tabular}
\end{ruledtabular}
\end{table*}

\section{Systems, Observables, and Main Results}

\emph{Hamiltonian hierarchies and states.}---Throughout, the spatial coordinate is the chain site $i\in\mathbb{Z}$, and microscopic fluxes across bond $(i,i+1)$ point to the right. Table~\ref{tab:systems} summarizes the two hierarchies and their stationary product laws (Sec.~S2~\cite{SM}).

For the Toda hierarchy, set $s_i = q_{i+1}-q_i$, $b_i = p_i$, and $a_i = e^{-s_i/2} > 0$. The tridiagonal Jacobi matrix $D$ has diagonal $b_i$ and off-diagonal $a_i$. In the equilibrium product state of parameters $P,\beta>0$, the $b_i$ are independent $\mathcal{N}(0,\beta^{-1})$ and $a_i^2$ are independent $\mathrm{Gamma}(P,\text{rate }\beta)$ (Eq.~(S5)~\cite{SM}). The mean stretch $\nu = \mathbb{E} s_i = \log\beta - \psi(P)$ can be positive, zero, or negative. Any fixed real polynomial $F$ defines a local trace Hamiltonian $\operatorname{tr}V(D)$ ($V'=-F$) and Lax flow $\dot D = [B,D]$ with skew-symmetric band generator $B = \tfrac{1}{2}(F(D)_> - F(D)_<)$. Standard Toda has $F(x)=-x$, momentum density $r_i(x) = p_i$, actual force current $j_i(x) = a_i^2 = e^{q_i-q_{i+1}}$, and stretch flux $j_i^s = f_{i+1} = -p_{i+1}$.

For the defocusing AL hierarchy, take independent complex variables $|\alpha_i|<1$ with density $(P/\pi)(1-|\alpha_i|^2)^{P-1}\,d^2\alpha_i$, $P>0$, stretch $s_i = -\log(1-|\alpha_i|^2)$, $d_i = e^{-s_i/2}$, and $\nu = 1/P$ (Eq.~(S6)~\cite{SM}). The unitary Cantero--Moral--Velázquez (CMV) matrix $D=LM$ is the product of even and odd layers of symmetric $2\times 2$ blocks $\bigl(\begin{smallmatrix}\bar\alpha_i & d_i \\ d_i & -\alpha_i\end{smallmatrix}\bigr)$~\cite{KN,N,S}. On an $n$-site open interval we set $\alpha_{-1}=-1$ and draw a Haar-uniform terminal phase $\alpha_{n-1}\in\mathbb{T}$ independent of internal variables, fixing both ends under the dynamics; conditional open-box estimates are integrated over this terminal phase. Any real trigonometric polynomial $F$ on $\mathbb{T}$ defines a local flow $\dot D = [B,D]$ via the spectral tilt $\dot{\log w_a} = F(a)-f_0$, with $B = \pi_{\mathrm{skew}}(Df'(D))$ and $F(z) = 2\operatorname{Re}(zf'(z))$ up to a constant~\cite{KN,N}. The standard AL equation uses $F(e^{i\theta}) = 2\sin\theta$ with $f_i = -2\operatorname{Im}(\alpha_{i-1}\bar\alpha_i)$; the real Schur flow $\dot\alpha_i = (1-|\alpha_i|^2)(\alpha_{i+1}-\alpha_{i-1})$ uses $F(e^{i\theta}) = 2\cos\theta$. The two first-harmonic charges are the real and imaginary parts of $D_{ii} = -\alpha_{i-1}\bar\alpha_i$.

In both hierarchies, write $r_i(\phi) = \phi(D)_{ii}$ for spectral densities and define the physical bond flux of each spectral weight by
\begin{equation}
 j_i(a) = -2\operatorname{Re}\!\sum_{x\le i<y}
   \overline{u_a(x)}\,B_{xy}\,u_a(y),
\label{eq:flux}
\end{equation}
a fixed-width sum satisfying continuity $\dot r_i(a) = j_{i-1}(a) - j_i(a)$ (Eq.~(S7)~\cite{SM}). On AL, locality and parity symmetry make the bulk flux invariant under shifting the layer origin, while transposing $D$ preserves diagonal spectral weights and prefix determinants (Sec.~S2~\cite{SM}). Here $u_a$ is a normalized eigenvector in a finite box, $r_i(a)=|u_a(i)|^2$, and $j_i(\phi)=\sum_a\phi(a)j_i(a)$, so $j_i(1)=0$ refers to the constant mark. Our results cover the full matrix of fluxes of $c s_i + r_i(\phi)$ for all smooth real spectral marks $\phi$ (with polynomial growth of every derivative on $\mathbb{R}$), including all local polynomial or trigonometric hierarchy charges.

\emph{Volume-first norm and regular current.}---For centered stationary observables $X_i, Y_i$, define the spatial covariance inner product (Eq.~(S4)~\cite{SM})
\begin{align}
 ([X],[Y]) &= \lim_{H\to\infty}\frac{1}{H}\,
   \mathbb{E}\!\left[
     \overline{\sum_{i=1}^{H}X_i}
     \sum_{j=1}^{H}Y_j
   \right] \nonumber\\
 &= \sum_{i\in\mathbb{Z}}
   \operatorname{Cov}(\overline{X_0},Y_i).
\label{eq:covnorm}
\end{align}
Brackets $[X]$ denote equivalence classes of centered spatial sums in the Hilbert-space completion of~\eqref{eq:covnorm}, where products inside brackets carry subtraction of their expectation. Stationary time translation acts as a strongly continuous unitary group $U_t$; let $\Pi$ be the orthogonal projection onto the \emph{entire} subspace of $U_t$-invariant vectors. For any physical flux $J$, the scaled regular-current increment on $[0,T\tau]$ is
\begin{equation}
 \mathcal{R}_T(\tau) = T^{-1/2}\int_{0}^{T\tau}\!
   U_t(1-\Pi)[J]\,dt.
\label{eq:RT}
\end{equation}
Its squared norm at $\tau=1$ is the two-sided triangular Kubo integral $\int_{-T}^{T}(1-|t|/T)\,((1-\Pi)[J],U_t(1-\Pi)[J])\,dt$, fixing the frequency resolution without assuming absolute integrability of the unsmoothed Kubo correlator.

To predict $\mathcal{R}_T(\tau)$ from the initial configuration alone, take centered conserved densities $X,Y$ and define the initial pair observable
\begin{equation}
 I_T(f;X,Y) = T^{-1/2}\sum_{d\in\mathbb{Z}}
   f(d/T)\,[X_0 Y_d].
\label{eq:IT}
\end{equation}
Interval overlaps of initial charges measured in windows of length proportional to $T$ span a dense family of weights $f$ (Sec.~S13~\cite{SM}). The limits are taken in strict order: spatial volume $H\to\infty$ first in~\eqref{eq:covnorm}, then observation time $T\to\infty$, and finally probe refinement. No information from any positive time enters the predictor.

\emph{Explicit spectral operators and signed pair predictor.}---Every coefficient in the predictor is determined statically by the initial law. Denote the spectral coordinate by $x$ (on $\mathbb{R}$ or $\mathbb{T}$), the expected site spectral measure by $\rho = \mathbb{E} r_i$ (a probability measure), and set
\begin{align}
 K(x,y) &= 2\log|x-y|, \quad
   g = \nu + \mathcal{K}1, \label{eq:Kg}\\
 (\mathcal{K}h)(x) &= \int K(x,y)h(y)\,\rho(dy), \\
 \mathcal{L} &= g - \mathcal{K}, \quad
   U = (\mathcal{L}|_{1^\perp})^{-1}P_0,
\label{eq:LU}
\end{align}
where $P_0 h = h - \rho(h)$ projects onto $1^\perp \subset L^2(\rho)$ (Eq.~(S25)~\cite{SM}). Because $\mathcal{K}$ is Hilbert--Schmidt and nonpositive on $1^\perp$ while $\inf g > 0$ (on AL, $\rho$ is Haar and $g = 1/P$; on Toda, $\rho = \partial_P(P m_P) = P m_P g$ with $\inf g > 0$ smoothly across $\nu=0$~\cite{EV}, Eq.~(S26)~\cite{SM}), $\mathcal{L}|_{1^\perp}$ has a bounded inverse $U$ even at zero Toda mean stretch, mapping the smooth polynomial-growth class to itself (Sec.~S7~\cite{SM}). Define the scattering operator $R = U - g^{-1}$ (multiplication by $g^{-1}$, kernel relative to $\rho$), the effective velocity, and the susceptibility weight:
\begin{equation}
 v = -UF, \qquad d\mu = g^2\,d\rho.
\label{eq:vmu}
\end{equation}
For the physical charge $c s_i + r_i(\phi)$, set $h = U\phi - c$. Using $\delta$ for centering and $j_i^s = f_{i+1}$, the corresponding normal density and physical flux are (Eq.~(S28)~\cite{SM})
\begin{align}
 N_h &= \delta r(\mathcal{L}h) - \rho(h)\delta s, \\
 J_h &= \delta j(\mathcal{L}h) - \rho(h)\delta j^s,
\label{eq:NhJh}
\end{align}
so $N_1 = -\delta s$ and $N_{U\phi-c} = c\delta s + \delta r(\phi)$. As we show below, the exact ballistic projection is $\Pi[J_h] = [N_{vh}]$ and the static susceptibility inner product is $([N_h],[N_k]) = \int hk\,d\mu$.

Writing $\Delta = v(y) - v(x)$, define the antisymmetric mark-scattering kernel $A_h$ and signed crossing indicator $W_\Delta$:
\begin{align}
 A_h(x,y) &= \tfrac{1}{2}R(x,y)\big(h(y)-h(x)\big), \\
 W_\Delta(r,\tau) &= 1_{r+\tau\Delta>0} - 1_{r>0}.
\label{eq:AhW}
\end{align}
The signed target pair kernel on $[0,T\tau]$ is
\begin{equation}
 a_{h,\tau}(r,x,y) = -A_h(x,y)\,W_\Delta(r,\tau),
\label{eq:targetkernel}
\end{equation}
which is invariant almost everywhere under $(r,x,y)\mapsto(-r,y,x)$. For any finite separated smooth sum $a_m(r,x,y) = \sum_\alpha f_\alpha(r) b_\alpha(x) d_\alpha(y)$, set $I_T(a_m) = \sum_\alpha I_T(f_\alpha; N_{b_\alpha}, N_{d_\alpha})$. Take $f_\alpha$ smooth and compactly supported. Equip two-leg kernels with the limiting symmetrized tensor norm
\begin{equation}
 \|a\|_{\mathrm{pair}}^2 = 2\,\|\operatorname{Sym} a\|_{L^2(dr\,d\mu(x)d\mu(y))}^2,
\label{eq:pairnorm}
\end{equation}
where $\operatorname{Sym} a(r,x,y) = \tfrac{1}{2}(a(r,x,y) + a(-r,y,x))$ (Eq.~(S34)~\cite{SM}).

\emph{Main exhaustion theorem.}---For every equilibrium state in Table~\ref{tab:systems}, every fixed hierarchy flow, every smooth real normal test $h$ of the stated class, any $\tau>0$, and any sequence $a_m$ of finite separated smooth approximants converging to $a_{h,\tau}$ in~\eqref{eq:pairnorm}, the regular current $\mathcal{R}_{T,h}(\tau)$ defined by~\eqref{eq:RT} for $J_h$ satisfies (Sec.~S10, Eq.~(S39)~\cite{SM})
\begin{align}
 \lim_{m\to\infty}\limsup_{T\to\infty}
   \big\|\mathcal{R}_{T,h}(\tau)
   - I_T(a_m)\big\|^2 &= 0, \label{eq:exhaust}\\
 \lim_{T\to\infty}
   \big(\mathcal{R}_{T,h}(\tau),\,
   \mathcal{R}_{T,k}(\sigma)\big)
   &= \min(\tau,\sigma)\,\mathcal{D}(h,k),
\label{eq:covlimit}
\end{align}
where $\sigma>0$ and the finite Onsager matrix is
\begin{align}
 \mathcal{D}(h,k)
 &= \frac{1}{2}\iint |\Delta|\,R(x,y)^2
   \big(h(y)-h(x)\big) \nonumber\\
 &\quad\times \big(k(y)-k(x)\big)\,
   d\mu(x)\,d\mu(y).
\label{eq:Dhk}
\end{align}
Whenever the flow is nontrivial ($F$ nonconstant), $\mathcal{D}(h,h) > 0$ for every nonconstant smooth $h$; the sole zero direction modulo constant densities is stretch ($h=\text{const}$), whose flux spatial sum is conserved.

Equation~\eqref{eq:exhaust} is strictly stronger than a match of diffusion coefficients: any independent diffusive mechanism contributing positive integrated power---even one orthogonal to every known quasiparticle mode---would leave a strictly positive limsup norm on the left-hand side of~\eqref{eq:exhaust}.

\emph{Concrete measurable examples.}---No linewidth fitting or evolved collision rate is needed to evaluate~\eqref{eq:Dhk}. For standard Toda ($F(x)=-x$), the momentum row $r_i(x) = p_i$ has physical force current $a_i^2 = e^{q_i-q_{i+1}}$ and normal test $h = Ux = v$, yielding strictly positive diffusion rate
\begin{equation}
 \mathcal{D}(v,v) = \frac{1}{2}\iint |\Delta|^3
   R(x,y)^2\,d\mu(x)\,d\mu(y) > 0,
\label{eq:Todamom}
\end{equation}
while the stretch row ($h=1$) has $\mathcal{D}(1,1)=0$ and exact ballistic variance $\int v^2\,d\mu = 1/\beta$. On defocusing AL, $\rho$ is uniform Haar on $\mathbb{T}$, $g = 1/P$, $\mathcal{K}$ has Fourier multipliers $-1/|n|$ for $n\neq 0$ (zero at $n=0$), and $R$ has explicit Fourier coefficients
\begin{equation}
 \widehat R_0 = -P, \qquad
 \widehat R_n = -\frac{P^2}{|n|+P} \quad (n\neq 0).
\label{eq:ALR}
\end{equation}
Thus the first harmonic charge $-\operatorname{Re}(\alpha_{i-1}\bar\alpha_i) = r_i(\cos\theta)$ has normal test $h = U\cos\theta = P\cos\theta/(1+P)$, static susceptibility $\int h^2 d\mu = 1/[2(1+P)^2]$ (matching the elementary product variance directly), and strictly positive diffusion rate $\mathcal{D}(h,h)>0$ under the standard AL flow $v(\theta) = -2P\sin\theta/(1+P)$.

\begin{figure}[!tbp]
\centering
\includegraphics[width=\columnwidth]{crossings.pdf}
\caption{\label{fig:crossings}Two ways to count the same crossing. (a)~Rays starting at $u,w$ cross in the space-time window $B$ with Jacobian $du\,dw=|\Delta|\,ds_*\,dz_*$. (b)~The signed indicator $W_\Delta(r,1)$ before multiplication by $-A_h$. Its width $|\Delta|$ in initial separation $r$ gives the relative-speed weight in Eq.~\eqref{eq:Dhk}.}
\end{figure}

\section{Microscopic Proof of Norm Exhaustion}

The proof rests on the exponential tilt of boundary spectral weights in an open Lax chain and unfolds in four steps: localizing a logarithmic corrector to obtain an exact bulk identity, determining the static susceptibility without assuming mode completeness, propagating initial pairs through an ordered primitive and a spectator lemma, and reducing the asymptotic crossings to a commutator.

\emph{Step 1: Band-matrix identity and localized logarithm.}---On an open box indexed from site $0$ with zero exterior currents, let $a$ run over the eigenvalues of $D$, $r_i(a) = |u_a(i)|^2$, $w_a = r_0(a)$, and let $\Phi_i$ be the monic characteristic polynomial of the compression of $D$ to sites strictly before $i$. Both open Jacobi and finite unitary CMV dynamics satisfy the exact relations (Secs.~S1--S2, Eq.~(S1)~\cite{SM}; see~\cite{KN,N})
\begin{align}
 \dot{\log w_a} &= F(a) - f_0, \quad
   \dot s_i = f_i - f_{i+1}, \label{eq:tilt}\\
 r_i(a) &= w_a|\Phi_i(a)|^2
   \exp\!\Bigl(\sum_{x<i} s_x\Bigr),
\label{eq:ortho}
\end{align}
where $f_i = r_i(F)$. With $K(a,b) = 2\log|a-b|$ off the diagonal and zero on it, define the shifted boundary logarithm (Eq.~(S2)~\cite{SM})
\begin{align}
 A_i(a) &= \log w_a
   + \sum_{x<i}\bigl\{s_x + (Kr_x)(a)\bigr\} \nonumber\\
 &= \log r_i(a) - 2\log|\Phi_i(a)|
   + \sum_{x<i}(Kr_x)(a).
\label{eq:Ai}
\end{align}
By~\eqref{eq:tilt} and telescoping continuity, $\dot A_i = F - f_i - Kj_{i-1}$ and $A_{i+1} - A_i = s_i + Kr_i$. Multiplying by $h(a)r_i(a)$ and applying the product rule with $B_i = \sum_a h(a)r_i(a)A_i(a)$ and $G_i = \sum_a h(a)j_i(a)A_{i+1}(a)$ yields the instantaneous identity (Eq.~(S3)~\cite{SM})
\begin{align}
 \dot B_i &= G_{i-1} - G_i + r_i(hF)
   + s_i j_i(h) - f_i r_i(h) \nonumber\\
 &\quad + \sum_{a,b} h(a)K(a,b) \nonumber\\
 &\qquad\times
   \bigl\{r_i(b)j_i(a) - j_{i-1}(b)r_i(a)\bigr\}.
\label{eq:Bi}
\end{align}
Adding the half local product (Eq.~(S8)~\cite{SM})
\begin{equation}
 \widetilde B_i = B_i + \frac{1}{2}\sum_{a,b}
   h(a)K(a,b)\,r_i(a)r_i(b)
\label{eq:Btilde}
\end{equation}
symmetrizes the flux in the braces to $j_i^* = (j_i + j_{i-1})/2$ (Eq.~(S15)~\cite{SM}): the last line becomes $\sum_{a,b} h(a)K(a,b)\{r_i(b)j_i^*(a) - j_i^*(b)r_i(a)\}$, which is antisymmetric in $(a,b)$ at a single site. Its coefficient can therefore be replaced by $\tfrac{1}{2}(h(a)-h(b))K(a,b)$, vanishing continuously on the diagonal $a=b$ without fitting any limiting two-point density.

Two technical inputs carry~\eqref{eq:Bi}--\eqref{eq:Btilde} into the infinite-volume stationary bulk. First, as shown in the Appendix (Secs.~S3--S4~\cite{SM}), the difference of logarithms in~\eqref{eq:Ai} localizes exponentially: in nested open boxes of sizes $n$ to $Cn$ with boundaries at least $c_0 n$ from site $i$, $\widetilde B_i$ and $G_i$ differ in every finite $L^p$ by at most $C_p e^{-c_p n}$, so their bulk limits have finite spatial variance~\eqref{eq:covnorm}. Second, fixed-time bulk dynamics $U_t$ is constructed from dyadic periodic boxes via iterated Duhamel on the high-probability isospectral event $\|D\|\le C\log n$, where local vector fields have Lipschitz constants $O((1+\log n)^m)$ and boundary disagreement at distance $c_0 n$ decays as $e^{-c' n\log n}$ (Sec.~S5, Eq.~(S16)~\cite{SM}). Taking smooth, compactly supported local cylinders as the initial core ensures bounded first derivatives on the growing Toda cutoff; by finite dependence of the product law, a radius-$r$ cylinder satisfies $\|[X]\| \le \sqrt{4r+1}\,\|X-\mathbb{E}X\|_2$, so finite-support approximation gives density in the spatial-covariance Hilbert space and isometry extends $U_t$ uniquely to a strongly continuous unitary group.

Passing~\eqref{eq:Bi}--\eqref{eq:Btilde} to the stationary bulk at fixed time uses the open-to-bulk likelihood ratio bound $\exp(O_{t_0}((1+\log n)^m))$ (conditioned on the AL terminal phase and integrated over it; Secs.~S2, S5~\cite{SM}); crucially, no open-box localization estimate is ever multiplied by an exponentially growing factor in the observation time $T$ once the bulk identity is established. To control the singular contracted kernel, introduce the weighted radius norm $b(X) = \sum_{m\ge 0}(1+m)^5\|X^{(m)}\|_4$ for centered radius-$m$ decompositions (Eq.~(S17)~\cite{SM}). For Fourier modes $e^{ik\theta}$ on $\mathbb{T}$ (or unit-band localized modes on $\mathbb{R}$ with Gaussian spectral decay), exponential locality implies $b(X) \le C\log^{C_2}(2+|k|)$, whereas factoring $t=a-b$ out of $(h(a)-h(b))K(a,b)$ leaves a smooth multiple of $t\log|t|$, whose Fourier coefficients decay as $O((1+|k|)^{-2})$. Thus the antisymmetrized kernel admits a separable expansion $\sum_\lambda c_\lambda X_\lambda Y_\lambda$ with (Eq.~(S18)~\cite{SM})
\begin{equation}
 \sum_\lambda |c_\lambda|\,b(X_\lambda)b(Y_\lambda) < \infty.
\label{eq:sep}
\end{equation}
An unmultiplied logarithm would fail~\eqref{eq:sep}.

Expanding the bulk spatial sum of~\eqref{eq:Bi}--\eqref{eq:Btilde} into constant, linear, and centered bilinear terms requires the expected current $\bar j = \mathbb{E} j_i$. For centered densities $X,Y$ with fluxes $L_X,L_Y$, define the oriented current minor (Eq.~(S19)~\cite{SM})
\begin{equation}
 M_d(X,Y) = [X_0 L_{Y,d} - L_{X,0}Y_{d+1}],
\label{eq:Md}
\end{equation}
and $M^* = \tfrac{1}{2}(M_0 + M_{-1})$. Since $\mathbb{E}(X_0 L_{Y,d} - L_{X,0}Y_{d+1})$ is independent of $d$ by continuity and vanishes as $d\to\infty$ by static clustering, the expectation of every centered minor vanishes. Averaging~\eqref{eq:Bi} therefore yields $g\bar j = \rho(u - F + K\bar j)$, where $u = \rho(F)$; since $\bar j$ has zero total mass, $\bar j = v\rho$ with $v = -UF$ (Eq.~(S27)~\cite{SM}). Substituting this relation into the linear terms gives exact coefficients $\mathcal{L}h, -\rho(h), \rho(vh), -\mathcal{L}(vh)$ on $\delta j, \delta f, \delta s, \delta r$, producing the exact bulk current reduction (Eq.~(S29)~\cite{SM})
\begin{align}
 [J_h] - [N_{vh}]
 &= \partial_t[\widetilde B_h] - \mathcal{M}_h, \label{eq:bulkid}\\
 \mathcal{M}_h
 &= M_0\bigl(s,r(h)\bigr) \nonumber\\
 &\quad + \iint h(a)K(a,b)\,M^*(r_b,r_a),
\label{eq:Mh}
\end{align}
where legs inside $M_0,M^*$ are centered and the integral denotes antisymmetric contraction ($M^*(X,Y) = -M^*(Y,X)$).

\emph{Step 2: Static susceptibility without mode completeness.}---We determine $C(h,k) = ([N_h],[N_k])$ purely statically (Sec.~S8~\cite{SM}). Differentiating either product law with respect to $P$ inserts the centered score $-\delta s$ per site, so holding a fixed polynomial trace observable constant gives
\begin{equation}
 C(h,1) = \rho'(\mathcal{L}h) - \rho(h)\nu'
 = \int h\,(g\rho' - \rho g')
 = \int h\,g^2\,d\rho,
\label{eq:Ch1}
\end{equation}
using $\partial_P(\rho/g) = \rho$ from the Toda density identity~\cite{EV} (Eq.~(S26)~\cite{SM}) or the Haar law on AL. To pass from polynomials to smooth marks on $\mathbb{R}$, the one-dimensional product Poincar\'e inequality (established on the positive bond $a_i$ with Gamma-distributed square via a weighted Hardy bound around a median) applied to $\operatorname{tr}\phi(D)$ yields (Eq.~(S33)~\cite{SM})
\begin{equation}
 \|[\delta r(\phi)]\|^2 \le C\!\int |\phi'|^2\,d\rho,
\label{eq:poincare}
\end{equation}
controlling Hermite approximation in a Gaussian weight dominating $\rho$ and $\rho'$.

Next, stationarity and continuity imply $([J_h],[N_k]) = ([N_h],[J_k])$ (differentiating the equal-time covariance in time and summing against separation). As shown in Step 3, the time average of the right-hand side of~\eqref{eq:bulkid} vanishes in norm, giving the exact ballistic projection $\Pi[J_h] = [N_{vh}]$ (Eq.~(S30)~\cite{SM}) for every fixed hierarchy flow. Hence $C(vh,k) = C(h,vk)$ in the \emph{same} static product state for every polynomial $F$ ($v = -UF$). Setting $k=1$ yields $C(h,UF) = \int h(UF)\,d\mu$; approximating any $P_0 k = U(\mathcal{L}k)$ via~\eqref{eq:poincare} and adding the constant mode~\eqref{eq:Ch1} establishes (Eq.~(S31)~\cite{SM})
\begin{equation}
 C(h,k) = ([N_h],[N_k]) = \int hk\,d\mu,
\label{eq:susc}
\end{equation}
without any Bethe-mode completeness postulate or time-averaging hypothesis over commuting flows.

\emph{Step 3: Ordered primitive, spectator lemma, and pair propagation.}---For centered legs $X,Y$ and separation weights $c_d$, define $P(c;X,Y) = \sum_d c_d[X_0 Y_d]$ and $P_T(c;X,Y) = P(T^{-1/2}c(\cdot/T);X,Y)$ (Sec.~S6~\cite{SM}). Expanding the covariance of $P(c;X,Y)$ into two cross pairings and a connected four-point cumulant gives the static bound (Eq.~(S20)~\cite{SM})
\begin{equation}
 \|P(c;X,Y)\| \le C\,b(X)b(Y)\,\|c\|_{\ell^2},
\label{eq:staticpair}
\end{equation}
because four radius-$m_i$ pieces have zero cumulant unless their support intervals form a connected family, yielding $O((1+\sum m_i)^3)$ offset triples. For piecewise smooth compact $c,d$, the connected contribution scales as $O(T^{-1})$, leaving the Gaussian pairing limit (Eq.~(S21)~\cite{SM})
\begin{align}
 \lim_{T\to\infty}\,&\bigl(P_T(c;X,Y),\,
   P_T(d;Z,W)\bigr) \nonumber\\
 &= \int \bar c(r)\bigl\{d(r)\,C_{XZ}C_{YW} \nonumber\\
 &\qquad + d(-r)\,C_{XW}C_{YZ}\bigr\}\,dr,
\label{eq:pairlimit}
\end{align}
where $C_{XZ} = ([X],[Z])$. In particular, for any sequence $R_m$ of centered observables with finite $b(R_m)$, taking the limsup at each \emph{fixed} $m$ yields the spectator bound (Eq.~(S22)~\cite{SM})
\begin{align}
 \limsup_{T\to\infty}\,&\|P_T(c;R_m,Y)\| \nonumber\\
 &\le \sqrt{2}\,\|c\|_2\|[R_m]\|\|[Y]\|,
\label{eq:spectator}
\end{align}
a bound with a common constant independent of $b(R_m)$; one then varies $m$ only after the $T\to\infty$ limit. This replaces mixed-time Gaussian factorization whenever a microscopic observable is approximated in the spatial norm~\eqref{eq:covnorm}.

Continuity at zero momentum yields $\partial_t[X_0 Y_d] = M_{d-1} - M_d$. Telescoping across separation $L$ separates any contact minor into a time derivative and a macroscopically spread remainder (Eq.~(S23)~\cite{SM}):
\begin{align}
 M_0 &= \partial_t C_L + E_L, \qquad
   E_L = L^{-1}\sum_{d=1}^{L} M_d, \label{eq:prim}\\
 C_L &= \sum_{d=1}^{L}\Bigl(1 - \frac{d-1}{L}\Bigr)[X_0 Y_d].
\label{eq:CL}
\end{align}
By~\eqref{eq:staticpair}, $\|C_L\| \le C_{XY}\sqrt{L}$ and $\|E_L\| \le C_{XY}/\sqrt{L}$ (and likewise for $M_{-1}$). Applying~\eqref{eq:prim} to any tail of~\eqref{eq:bulkid}--\eqref{eq:Mh} gives, by stationarity (Eq.~(S24)~\cite{SM}),
\begin{align}
 \biggl\|T^{-1/2}&\int_{0}^{T}\!
   U_t R_{\mathrm{tail}}\,dt\biggr\|
 \le \frac{2\|[C_{\mathrm{tail}}]\|}{\sqrt{T}} \nonumber\\
 &\quad + C\Bigl(\sqrt{\frac{L}{T}}
   + \sqrt{\frac{T}{L}}\Bigr)
   \sum_{\mathrm{tail}}|c_\lambda|\,C_\lambda.
\label{eq:tailbound}
\end{align}
Choosing $L = \lceil T\rceil$ yields a uniform $O(1)$ bound on all tails via~\eqref{eq:sep}, confirming that $T^{-1}\int_0^T U_t([J_h]-[N_{vh}])\,dt \to 0$ and hence $\Pi[J_h] = [N_{vh}]$ (Eq.~(S30)~\cite{SM}).

To propagate initial pairs $I_T(a)$ on the Euler scale, differentiate $U_{Ts} I_T(a_s)$ for a smooth compactly supported test $a_s(r,x,y)$ solving $\partial_s a_s + \Delta\partial_r a_s = 0$ (Sec.~S9~\cite{SM}). Continuity brings out $M_d$ weighted by $c'(d/T) + O(T^{-1})$. To replace the fluxes inside $M_d$ by their ballistic projections $N_{vh},N_{vk}$, substitute the local version of~\eqref{eq:bulkid}: first truncate~\eqref{eq:sep}, then apply~\eqref{eq:prim} at a \emph{fixed} distance $m$. Its averaged remainder $E_m$ has spatial norm $O(m^{-1/2})$, so paired with a smooth spectator it contributes limsup $O(m^{-1/2})$ by~\eqref{eq:spectator} and stationarity; spatial differences move onto the smooth kernel at cost $O_m(T^{-1})$, while time derivatives integrate by parts in scaled time (the differentiated spectator costs $T$ but is a spatial difference by continuity, restoring $T^{-1}$). Sending $T\to\infty$ before $m\to\infty$ and removing compact cutoffs via~\eqref{eq:pairlimit} and unitarity establishes strong pair propagation (Eq.~(S35)~\cite{SM}):
\begin{equation}
 U_{T\tau} I_T(a) \simeq
 I_T\bigl(a(r+\tau\Delta,x,y)\bigr),
\label{eq:prop}
\end{equation}
uniformly on compact $\tau$ intervals, with no uniform bound required on the Toda velocity.

\emph{Step 4: Crossings, commutator cancellation, and positivity.}---For any fixed minor in~\eqref{eq:Mh} with normal legs, choose $L = \lceil bT\rceil$ in~\eqref{eq:prim} (Sec.~S10~\cite{SM}). The integrated remainder $T^{-1/2}\int_0^{T\tau} U_t E_L\,dt$ costs $O(\tau/\sqrt{b})$. Meanwhile, the endpoint difference $T^{-1/2}(U_{T\tau} - 1)C_L$ has separation kernel equal to the translated minus untranslated ramp $1_{r>0}(1-r/b)_+$ by~\eqref{eq:prop}. As $b\to\infty$, this difference converges in $L^2(dr)$ for every fixed $\Delta$ to $W_\Delta(r,\tau) = 1_{r+\tau\Delta>0} - 1_{r>0}$, with squared norm bounded uniformly by $2\tau|\Delta|$. By dominated convergence and the uniform tail bound~\eqref{eq:tailbound}, the full integrated minor $\mathcal{M}_h$ converges to $I_T(A_h W_\Delta)$, where $A_h$ is the antisymmetric two-leg tensor of $\mathcal{M}_h$ in normal mode coordinates ($s \mapsto -1$, $r(\phi)\mapsto U\phi$).

Viewing two-leg kernels as operators on $L^2(\rho)$ (first variable on the left) and writing $H_h k = hk$, the two terms of~\eqref{eq:Mh} combine into (Eq.~(S36)~\cite{SM})
\begin{align}
 A_h &= \tfrac{1}{2}\bigl(
   -1\otimes Uh + Uh\otimes 1 \nonumber\\
 &\qquad + U[\mathcal{K},H_h]U\bigr)
   = \tfrac{1}{2}[U,H_h].
\label{eq:comm}
\end{align}
Indeed, replacing $\mathcal{K} = g - \mathcal{L}$ eliminates the multiplication operator $g$, while $U\mathcal{L} = \mathcal{L}U = P_0 = 1 - |1\rangle\langle 1|$ gives $U[\mathcal{K},H_h]U = [U,H_h] + 1\otimes Uh - Uh\otimes 1$, canceling the stretch rank-one terms identically. Writing $U = g^{-1} + R$ and iterating $gU = P_0 + \mathcal{K}U$ yields (Eq.~(S37)~\cite{SM})
\begin{align}
 R &= -g^{-1}|1\rangle\langle 1|
   + g^{-1}\mathcal{K}P_0 g^{-1} \nonumber\\
 &\quad + g^{-1}\mathcal{K}U\mathcal{K}g^{-1},
\label{eq:Rdecomp}
\end{align}
so $R(x,y)$ has leading logarithmic part $K(x,y)/(g(x)g(y))$ plus a locally bounded continuous remainder, and $[g^{-1},H_h]=0$ gives $A_h(x,y) = \tfrac{1}{2}R(x,y)(h(y)-h(x))$ (Eq.~(S38)~\cite{SM}). Since~\eqref{eq:bulkid} carries a minus sign in front of $\mathcal{M}_h$, while $T^{-1/2}(U_{T\tau}-1)[\widetilde B_h]\to 0$ in norm, we obtain~\eqref{eq:exhaust}--\eqref{eq:Dhk} with limiting signed predictor $-A_h W_\Delta$.

Two immediate consequences follow. First, deleting velocity ties $|\Delta|\le\delta$ changes the squared norm by at most $2\tau\delta\|A_h\|_{L^2(\mu\otimes\mu)}^2$, regardless of how many spectral points share a speed. Second, strict positivity $\mathcal{D}(h,h)>0$ for nonconstant smooth $h$ and nontrivial $F$ follows directly: on AL, $v = -UF$ is nonconstant trigonometric; on Toda, if $v\equiv c$ on an open interval, then differentiating $\nu c - \mathcal{K}(v-c) = u - F$ there implies that the Cauchy transform $2\int (v(y)-c)\rho(dy)/(z-y)$ agrees with $F'(z)$ on the interval and hence throughout the upper half-plane, contradicting its decay to zero along $+i\infty$ for nonconstant polynomial $F$. Since $h'\neq 0$ on some interval and $R(x,y)\neq 0$ for sufficiently close distinct points by~\eqref{eq:Rdecomp}, continuity off the diagonal and strictly positive $\rho$ guarantee $\mathcal{D}(h,h) > 0$ (Sec.~S10~\cite{SM}).

\section{Space-Time Observables, Non-Gaussian Law, and Operational Resolution}

\emph{Equilibrium second-moment sum rule.}---Let $S_h(l,t) = \mathbb{E}[N_h(l,t)N_h(0,0)]$ be the connected equilibrium density response to a local source for $N_h(0,0)$. Expanding the structure factor of $N_h(T)-N_h(0)$ at zero wavenumber, justified by superpolynomial fixed-time clustering from~\eqref{eq:sep} and Duhamel propagation, gives the exact separation of ballistic and diffusive scales (Sec.~S11, Eq.~(S40)~\cite{SM}):
\begin{align}
 \sum_{l\in\mathbb{Z}} l^2
   \bigl\{S_h(l,T) - S_h(l,0)\bigr\}
 &= \biggl\|\int_{0}^{T}\! U_t[J_h]\,dt\biggr\|^2
   \nonumber\\
 &= T^2\!\int v^2 h^2\,d\mu \nonumber\\
 &\quad + T\,\mathcal{D}(h,h) + o(T),
\label{eq:sumrule}
\end{align}
using the exact orthogonality $\Pi[J_h] = [N_{vh}]$, \eqref{eq:susc}, and~\eqref{eq:covlimit}. Adding a local spatial divergence (polarization change) to a density shifts the integrated current by a bounded endpoint and leaves~\eqref{eq:exhaust}--\eqref{eq:Dhk} invariant, whereas~\eqref{eq:sumrule} requires the same density gauge at both endpoints. A finite coefficient $\mathcal{D}(h,h)$ measures normal broadening of this moment and does not imply a single heat kernel for a continuum of velocities.

\emph{Finite-window regular current and non-Gaussian law.}---In a second experiment at fixed aspect ratio, no spatially constant detector is used, and convergence holds in the \emph{ordinary probability $L^2$ norm} (Sec.~S12~\cite{SM}). On $s\in[0,\tau]$ use a finite sum of tests $B(s,u,x)=\psi(s,u)h(x)$ with smooth $\psi$ of compact spatial support and marks as in Sec.~II, or a smooth $B$ of compact spatial and spectral support. Setting $D_{h,i} = J_{h,i} - N_{vh,i}$ with the local representatives~\eqref{eq:NhJh}, measure
\begin{equation}
 Z_T(B) = \frac{1}{T}\int_{0}^{T\tau}\!\sum_{i\in\mathbb{Z}}
   D_{B(t/T,i/T,\cdot),i}(t)\,dt,
\label{eq:ZTB}
\end{equation}
and compare it to initial centered pair observables
\begin{align}
 \mathcal{I}_T(a) &= \frac{1}{T}\sum_{i,j\in\mathbb{Z}}
   c(i/T,j/T) \nonumber\\
 &\quad\times \bigl(N_{h,i}N_{k,j}
   - \mathbb{E}\,N_{h,i}N_{k,j}\bigr),
\label{eq:calIT}
\end{align}
for $a(u,w,x,y) = c(u,w)h(x)k(y)$, extended by completion in $2\|\operatorname{Sym} a\|_{L^2(du\,dw\,d\mu(x)d\mu(y))}^2$ under simultaneous exchange $(u,x)\leftrightarrow(w,y)$ (Eqs.~(S41)--(S42)~\cite{SM}).

Given initial coordinates $u,w$ and $\Delta = v(y)-v(x)\neq 0$, the two ballistic rays cross at $s_* = (u-w)/\Delta$ and $z_* = u + s_* v(x)$ [Fig.~\ref{fig:crossings}(a)]. Define the signed crossing kernel (zero on velocity ties)
\begin{align}
 a_B(u,w,x,y)
 &= -\operatorname{sgn}(\Delta)\,1_{0<s_*<\tau} \nonumber\\
 &\quad\times A_{B(s_*,z_*,\cdot)}(x,y).
\label{eq:aB}
\end{align}
To prove $Z_T(B) \simeq \mathcal{I}_T(a_B)$ in ordinary $L^2$ (Eq.~(S43)~\cite{SM}), replace the zero-momentum primitive by the local identity (Eq.~(S45)~\cite{SM})
\begin{align}
 \partial_t(X_i Y_{i+d})
 &= M_{d-1,i} - M_{d,i} \nonumber\\
 &\quad + L_{X,i-1}Y_{i+d} - L_{X,i}Y_{i+d+1},
\label{eq:localminor}
\end{align}
where $M_{d,i}=X_iL_{Y,i+d}-L_{X,i}Y_{i+d+1}$ and the last two terms form a spatial difference in $i$ at fixed $d$. Telescoping against a smooth unit-mass mollifier $g_\epsilon(d/T)$ supported on $(0,\epsilon)$ controls infinite label tails at $\epsilon=1$, bounds endpoint and spatial-gradient terms by $O(\sqrt{\epsilon + 1/T})$ via the two-coordinate static array bound $\|c\|_{\ell^2(\mathbb{Z}^2)}$, and lets the two-coordinate spectator argument translate both legs separately. For $B=\psi h$, before multiplying by $-A_h$, the oriented minor produces the mollified crossing integral (Eq.~(S46)~\cite{SM})
\begin{equation}
 \Delta\!\int_{0}^{\tau}\!
   \psi\bigl(s,u+sv(x)\bigr)\,
   g_\epsilon(w-u+s\Delta)\,ds,
\label{eq:mollified}
\end{equation}
which converges in $L^2$ as $\epsilon\to 0$ to the signed window value at the crossing in~\eqref{eq:aB}. Since $du\,dw = |\Delta|\,ds_*\,dz_*$, the limiting space-time covariance is strictly local (Eq.~(S44)~\cite{SM}):
\begin{align}
 \lim_{T\to\infty}\mathbb{E}\,|Z_T(B)|^2
 &= \int_{0}^{\tau}\!ds\int du \nonumber\\
 &\quad\times \mathcal{D}\bigl(
   B(s,u,\cdot),B(s,u,\cdot)\bigr).
\label{eq:localcov}
\end{align}

At positive limiting variance, $Z_T(B)$ is not asymptotically Gaussian (Sec.~S14~\cite{SM}). For fixed smooth compact spatial weights, initial linear sums divided by $\sqrt{T}$ obey an independent-block central limit theorem (blocks of length $\lfloor\sqrt{T}\rfloor$ separated by $2r+1$ sites, with Lyapunov fourth moment $O(m^2)$ from the connected-interval count). Combining polynomial mapping on finite rectangles with the $L^2$ comparison~\eqref{eq:aB} and Gaussian product isometry, let $\{\lambda_j\}$ be the eigenvalues of the real symmetric Hilbert--Schmidt kernel $a_B$ on $L^2(du\,d\mu(x))$. Then in the reference equilibrium state (Eqs.~(S48)--(S49)~\cite{SM}),
\begin{equation}
 Z_T(B) \Longrightarrow
 \sum_{j}\lambda_j(G_j^2 - 1),
\label{eq:chaos}
\end{equation}
for independent standard real Gaussians $G_j$. Whenever the variance~\eqref{eq:localcov} is positive, the limiting law has strictly positive fourth cumulant
\begin{equation}
 \kappa_4 = 48\sum_{j}\lambda_j^4 > 0,
\label{eq:kappa4}
\end{equation}
which distinguishes initial pair crossings from a Gaussian source of the same covariance.

\emph{Subleading density field.}---For a smooth compact spatial detector $p$ and compact spectral test $h$, set $b(s,u,x) = h(x)p(u+(\tau-s)v(x))$. Differentiating $\sum_i N_{b(t/T,i/T,\cdot),i}(t)$ cancels the linear ballistic terms via $\partial_s b + v\partial_u b = 0$, leaving (Eq.~(S47)~\cite{SM})
\begin{align}
 \sum_{i\in\mathbb{Z}}\bigl\{p(i/T)\,N_{h,i}(T\tau)
   &- N_{b(0,i/T,\cdot),i}(0)\bigr\} \nonumber\\
 &\simeq \mathcal{I}_T(a_{\partial_u b}).
\label{eq:subleading}
\end{align}
Divided by $T$ in density units, the $O(1/T)$ fluctuation remaining after transporting the \emph{actual} initial ballistic waves is predicted in mean square by their initial pair products.

The variance comparison~\eqref{eq:exhaust}--\eqref{eq:Dhk} and smoothed current limit~\eqref{eq:aB}--\eqref{eq:subleading} apply to the equilibrium product laws in Table~\ref{tab:systems} and fixed smooth spectral tests. For finite-window observables~\eqref{eq:ZTB} and~\eqref{eq:subleading}, the mean prediction transfers by Cauchy--Schwarz to any preparation whose likelihood ratio against equilibrium is uniformly bounded in reference $L^2$ (and the mean-square error transfers for uniformly bounded likelihood ratios), covering nonlinear reweightings of finitely many initial fluctuation measurements. Finite-amplitude macroscopic inhomogeneities can have exponentially growing likelihood norms and would require new uniform bounds on the corrector and fluctuation sums in the evolving nonstationary state, as would shrinking spectral windows or parameter limits that destroy static localization. Comparing a tagged-particle variance, an unsubtracted ballistic current, or a different order of limits with~\eqref{eq:exhaust} would not test independent diffusion.

\emph{Operational resolution and discriminating control.}---In an actual experiment, the linear subtraction and quadratic predictor carry distinct precision requirements (Sec.~S13~\cite{SM}). A calibration error $e$ in the linear subtraction $[N_{vh}]$ costs $\sqrt{T}\,e$ in~\eqref{eq:RT}, so it requires $o(T^{-1/2})$ accuracy; by exponential localization (Appendix), finite-window matrix diagonals on radius $C\log(2+T)$ achieve this accuracy for sufficiently large fixed $C$, requiring only one weighted spatial sum and the stretch. By contrast, the quadratic predictor uses a fixed finite list of scaled-interval overlaps and actual polynomial trace densities (plus stretch), refined \emph{after} $T\to\infty$; no microscopic eigenvectors or norming constants are needed. Adjoining an independent stationary noise with covariance per site $c(t)$ satisfying $\int|c(t)|\,dt < \infty$ and $\int c(t)\,dt > 0$ yields zero cross term with every initial predictor and leaves an asymptotic residual $\int c(t)\,dt > 0$. Conversely, a vanishing infimum over initial pairs bounds from above the residual after admitting arbitrary higher-order initial correlations and dynamical feedback, removing any need for a quasiparticle completeness assumption.

\section{Higher Moments and Triangular Current Correlations}\label{sec:triangle}

The finite-window comparison~\eqref{eq:ZTB}--\eqref{eq:chaos} strengthens from mean square to every finite $L^p$ ($p\ge 2$): for any fixed smooth compact window $B$ and finite symmetric separated smooth approximants $a_m\to a_B$ in Hilbert--Schmidt norm on $L^2(du\,d\mu(x))$, the same-sample error vanishes, $\lim_{m\to\infty}\limsup_{T\to\infty}\|Z_T(B)-\mathcal{I}_T(a_m)\|_p=0$. Hence all fixed-order joint moments of any finite list of windows converge to those of the Gaussian-chaos limits $Q(a_B)=\sum_j\lambda_j(G_j^2-1)$ in~\eqref{eq:chaos}. For the proof, replace $b(X)$ by $b_p(X)=\sum_{m\ge 0}(1+m)^5\|X^{(m)}\|_{2p}<\infty$. For a product law, splitting into residue classes, coloring independent components and symmetrizing give single-time $L^p$ bounds on linear and centered bilinear sums in terms of the $\ell^2$ norms of their coefficients. With~\eqref{eq:localminor} at mollifier width $\epsilon T$, these control infinite-label tails uniformly in $L^p$ (via $\epsilon=1$) and bound the measured current in every fixed higher norm. The block central limit theorem and $\|Q(a)\|_q\le C_q\|a\|_{\mathrm{HS}}$ give a common limiting bound for the approximants at $q>p$. Interpolating the error with the second-norm result gives the claim.

\begin{figure}[!tbp]
\centering
\includegraphics[width=\columnwidth]{memory.pdf}
\caption{\label{fig:memory}A three-current signal despite zero pair covariance. (a)~Each pair of windows shares one initial ray. The centers at times $1,2,3$ have scaled sites $0,u,0$, with $u=v_0$. (b)~Coefficient of the width cubed in the connected third moment for the physical AL time, $P=1$. The curve evaluates Eq.~\eqref{eq:triangle} at the centers for interior slopes; the circle marks $u=1/2$. At $u=1$ the small-width power changes to two.}
\end{figure}

By~\eqref{eq:localcov}, disjoint windows have zero limiting covariance since two ballistic rays cross at most once. Yet three windows with disjoint time supports can form a closed ballistic triangle linked by three initial fluctuations---each shared along one edge and scattering at both endpoint windows---yielding a positive connected third moment [Fig.~\ref{fig:memory}(a)]. This cycle links three currents after subtracting their linear rows, in contrast to the leading Euler three-point amplitudes of nonlinear projection~\cite{NP}. Set $h=v=-UF$ (ballistic subtraction $N_{v^2}$): ordinary Toda momentum $r_i(x)=p_i$ ($F=-x$) and the negative first sine tilt mark $\phi(e^{i\theta})=-2\sin\theta$ (density $-f_i$) in defocusing AL. For $B_i(s,z,x)=\psi_i(s,z)v(x)$ supported in $(0,\tau)\times\mathbb{R}$, \eqref{eq:AhW} and~\eqref{eq:aB} give the signed kernel
\begin{align}
 a_{B_i}(u,w,x,y) &= -\tfrac{1}{2}R(x,y)|\Delta|
   \nonumber\\
 &\quad\times
   \psi_i(s_*,z_*)\,1_{0<s_*<\tau}.
\label{eq:aBv}
\end{align}
$R(x,y)<0$ everywhere off the diagonal in both hierarchies: on AL, \eqref{eq:ALR} sums to $R(\theta,\theta')=-P^2\int_0^1 t^{P-1}(1-t^2)|1-te^{i(\theta-\theta')}|^{-2}\,dt$; on Toda, $\chi(x)=-g(x)R(x,y)$ satisfies $(|\partial_x|/(2\pi)+\rho/g)\chi=\delta_y/g(y)$ with $\chi(\pm\infty)=1$, whose nonlocal maximum principle excludes nonpositive minima away from $y$. For nonnegative $\psi_i$ in disjoint time intervals with regular edge slopes, Wick contraction of the three centered limits and integration over shared initial ray positions yield
\begin{align}
 &\lim_{T\to\infty}\mathbb{E}\bigl[
   Z_T(B_1)Z_T(B_2)Z_T(B_3)\bigr] \nonumber\\
 &\quad = 8\operatorname{Tr}
   (a_{B_1}a_{B_2}a_{B_3}) \nonumber\\
 &\quad = 8\!\int\prod_{i=1}^{3}
   \bigl[ds_i\,dz_i\,\psi_i(s_i,z_i)\bigr]
   \nonumber\\
 &\qquad\times\!\int\prod_{e=ij}
   \frac{d\ell_{v_e}(x_e)}{|s_i-s_j|}
   \nonumber\\
 &\qquad\times
   \Gamma_{12,23}\Gamma_{23,31}\Gamma_{31,12},
\label{eq:triangle}
\end{align}
where $e=ij\in\{12,23,31\}$ has slope $v_e=(z_j-z_i)/(s_j-s_i)$, $\Gamma_{e,e'}=\Gamma(x_e,x_{e'})$, and, off velocity ties,
\begin{align}
 d\ell_q(x) &= \sum_{v(y)=q}
   \frac{\mu'(y)}{|v'(y)|}\,\delta_y(dx),
   \label{eq:slope-meas}\\
 \Gamma(x,y) &= -\tfrac{1}{2}R(x,y)\Delta^2 > 0,
\label{eq:tri-vertex}
\end{align}
with $\mu'$ the density of $d\mu=g^2 d\rho$ (Lebesgue or angle).

Choose smooth nonnegative compact shapes $\varphi_i$ with $\varphi_i(0,0)>0$ and $\int\varphi_i=1$, and normalize $\psi_i(s,z)=\eta^{-1}\varphi_i((s-s_i^0)/\eta,(z-z_i^0)/\eta)$ so each variance~\eqref{eq:localcov} stays fixed. Take $\eta\to 0$ \emph{after} the thermodynamic and $T\to\infty$ scale limits. Centers $(1,0)$, $(2,v_0)$, $(3,0)$ ($\tau>3$, $v_0\neq 0$) fix slopes $(v_0,-v_0,0)$ and time steps $(1,1,2)$, so at regular slopes in the speed range, \eqref{eq:triangle} equals $c(v_0)\eta^3+o(\eta^3)$ with $c(v_0)>0$ (reversing the charge flips the sign). On Toda, $v$ is odd with $v'(0)>0$ and $v(x)\to+\infty$ as $x\to+\infty$, so there is no speed cone. Every such open array admits an open set of regular slopes with positive contribution; the narrow-window coefficient above applies at regular slopes. On defocusing AL, $v(\theta)=-V\sin\theta$ with $V=2P/(1+P)$, and each of the two circle branches at $|q|<V$ carries weight $[2\pi P^2(V^2-q^2)^{1/2}]^{-1}$ in $d\ell_q$; at $P=1$ and slope $v_0=1/2$, summing the eight branch triples yields $c(1/2)\in(0.00077005267,0.00077005268)$. Above the cone ($|v_0|>V$), \eqref{eq:triangle} vanishes identically for small $\eta$; on the edge ($|v_0|=V$), the two inverse-square-root densities are transverse and integrable, and the coalescing branches add to give a leading term $c_{\rm edge}\eta^2$ with $c_{\rm edge}>0$. Full estimates, including sign proofs, $L^p$ array bounds, and triangle geometry, appear in Supplemental Material~\cite{SM} (Secs.~S15--S16).

\section{Relation to Kinetic Theory and Prior Results}

The two-particle scattering formula and its interpretation as diffusion from ballistic convection are established ideas of GHD~\cite{FF,C,D,K}. In~\cite{FF} (Secs.~3.3--4.2, Eqs.~(3.53)--(3.54), (4.2)--(4.14)), the two-particle-hole mechanism identifies the relative velocity $|\Delta|$ and scattering factor, extending to classical models by analogy; our proof controls all terms directly without truncating a form-factor expansion. In~\cite{C} (Supplemental Secs.~S3--S4, Eqs.~(S66)--(S74)), the convective expansion yields a quadratic lower bound using an infinite-temperature trace and a speed bound, which motivates the test but cannot bound the orthogonal complement. Reference~\cite{D} (Eq.~(159)) sharply distinguishes subspace inclusion from equality; in~\cite{K} (Eqs.~(44), (95)--(103), pp.~28--29), equating the full and projected Kubo weights removes independent noise, while the alternative higher-time argument at Eqs.~(102)--(103) invokes molecular chaos across added commuting flows. Here equality follows from the band-matrix current identity~\eqref{eq:bulkid} and the explicit upper bound~\eqref{eq:tailbound}, using commuting flows solely to establish the \emph{static} covariance identity~\eqref{eq:susc}.

For the Toda lattice specifically, our static inputs draw on Aggarwal's eigenfunction correlator bound~\cite{AS} (Assumption~2.8, Lemma~3.16, Corollary~3.17, Lemma~3.18, Lemma~5.1) and static density-of-states analysis~\cite{EV} (Definition~1.2, Lemmas~3.1--3.3, 3.14, Remark~3.15, Appendix~A.2, Remarks~A.5 and A.9), extended across zero mean stretch by scaling invariance and zero-mean inversion of $\mathcal{L}$. Related fluctuation studies establish leading Gaussian scaling of integrated currents at sufficiently small shape parameter $P$~\cite{AN} (Definition~2.5, Theorem~2.12, Sec.~11.3) and examine tagged-quasiparticle diffusion versus diagonal bulk coefficients in fluid coordinates~\cite{Q} (Sec.~4, Eqs.~(45)--(50); Sec.~5, Eqs.~(51)--(56); Appendix~B). Neither a leading weak fluctuation limit nor a per-label displacement bound determines the subleading spatially summed regular current norm~\eqref{eq:exhaust} at arbitrary $P,\beta>0$ (Sec.~S1~\cite{SM}). For AL, the CMV Lax structure, exponential tilt of norming constants, and local continuity currents~\cite{KN,N,S} serve as microscopic inputs; our result establishes regular-current norm exhaustion and the non-Gaussian space-time law at positive variance across the spectral hierarchies of both models.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820304/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820304}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\appendix*
\section{Localization of the Logarithmic Corrector}

We outline the central technical estimate of the paper (Secs.~S3--S4~\cite{SM}): why the logarithmic corrector $\widetilde B_i$ in~\eqref{eq:Btilde} and its flux $G_i$ converge exponentially in every finite $L^p$ across nested open boxes, yielding finite spatial variance~\eqref{eq:covnorm}.

\emph{Three static initial-time estimates.}---On open boxes of length at most $Cn$, allowing arbitrary fixed polynomial losses $Cn^m$, the initial random Lax matrix $D$ satisfies three static bounds (Sec.~S3~\cite{SM}):
\begin{enumerate}
 \item \emph{Eigenfunction correlator:} $\mathbb{E}\sum_a |P_a(x,y)| \le C n^m e^{-c|x-y|}$, where $P_a$ is the spectral projection onto eigenvalue $a$.
 \item \emph{Minimum-gap tail:} for $0<u<1$, $\Pr(\min_{a\neq b}|a-b|<u) \le C n^m u^\gamma$ for some $\gamma>0$.
 \item \emph{One-site spectral averaging:} conditional on the prefix matrix strictly left of site $i$, $\mathbb{E}\,r_i(da)$ has bounded density with respect to arclength on the spectral curve (with polynomial moment bounds on $\|D\|$ on $\mathbb{R}$).
\end{enumerate}

For Toda, estimate~1 follows by summing Corollary~3.17 of~\cite{AS}; at zero mean stretch $\nu=0$, choose $\beta_*$ with $\log\beta_*\neq\psi(P)$ and multiply the matrix at $\beta_*$ by $\sqrt{\beta_*/\beta}$ to obtain the law at $\beta$ with unchanged spectral projections. Estimate~3 follows from integrating the independent Gaussian diagonal $b_i$ in the $ii$ resolvent $1/(b_i - z - \Sigma(z))$. Estimate~2 then follows from rank-one interlacing upon resampling $b_i$, giving $\mathbb{E}[N_I(N_I-1)] \le C n^2 |I|^2$ for any interval $I$, and covering $[-u^{-1/2},u^{-1/2}]$ by overlapping $4u$-intervals.

For defocusing AL, writing $\alpha_i = t_i e^{i\phi_i}$ and conjugating diagonally factors $D$ into real orthogonal layers interleaved with independent Haar phases $e^{i(\phi_{i-1}-\phi_i)}$ (with $\phi_{-1}=0$ and the independent Haar terminal phase at $n-1$), even conditional on all moduli. Varying one phase is a rank-one unitary perturbation whose spectral weight is $r_i$ (for phases between layers, layer unitarity forces intermediate eigenvector moduli to match original ones site by site). Because the diagonal return amplitudes for positive powers based at this channel carry only strictly positive powers of that phase, averaging gives Haar measure, proving estimate~3; arc interlacing of $\sum_a r_i(a)\cot((\theta-\theta_a)/2)$ gives estimate~2 with $Cn^2 u$. For estimate~1, averaging $\sum_a r_i(a)|u_a(x)/u_a(i)|$ ($x<i$) over that phase reduces by the orthogonal-polynomial recursion to a product of factors $d_k/|1-\bar\alpha_k\zeta_k|$; each factor has conditional second moment $1$ by the Poisson integral and strictly smaller first moment by strict Cauchy--Schwarz and the nondegenerate Beta radial law, yielding exponential decay upon backward integration.

\emph{On-shell regularization with exact prefix self-subtraction.}---Fix site $i$ at distance at least $c_0 n$ from both boundaries of a box of size $[n,Cn]$, and set $P = 1_{x<i}$, $D_- = PDP|_P$ (Sec.~S4~\cite{SM}). Displace $a$ normally by $\epsilon>0$ to $z = a+i\epsilon$ (line) or $z=(1+\epsilon)a$ (circle), set $k_\epsilon(a,b) = 2\log|z-b|$, and define (Eqs.~(S9)--(S10)~\cite{SM})
\begin{align}
 E_i^\epsilon(a) &= 2\log|\det(z - D_-)|
   - \operatorname{tr} P k_\epsilon(a,D), \label{eq:Eeps}\\
 p_\epsilon(a,b) &= \epsilon^2/|z-b|^2, \\
 A_i^\epsilon(a)
 &= \log\bigl(\epsilon
   + \langle i|p_\epsilon(a,D)|i\rangle\bigr)
   - E_i^\epsilon(a) \nonumber\\
 &\quad - 2\log\epsilon\,
   \operatorname{tr} P p_\epsilon(a,D).
\label{eq:Aeps}
\end{align}
The final term subtracts the smoothed self-contribution to the \emph{prefix} $P$, not a full unit weight; omitting this subtraction introduces a divergent $2\log\epsilon\sum_{x<i}r_x(a)$ even for localized modes. Replacing $A_i$ by $A_i^\epsilon$ (and $K$ by $k_\epsilon - 2\log\epsilon\,p_\epsilon$ in~\eqref{eq:Btilde}) incurs $L^p$ error at most $C n^m\epsilon^{\delta_p}$: on gaps larger than $\sqrt{\epsilon}$, off-diagonal errors are $O(\sqrt{\epsilon}+\epsilon|\log\epsilon|)$, while the rare small-gap event is bounded by H\"older and estimate~2. For the determinant term, each root $\lambda$ of $\det(\lambda-D_-)=0$ lies on $\mathbb{R}$ or the closed unit disk, so shifting $a\to z$ increases $|a-\lambda|$ and changes $2\log|a-\lambda|$ by at most $2\log(1+\epsilon/|a-\lambda|)$; integrating its $p$-th power against $r_i(da)$ via estimate~3 gives $O_p(\sqrt{\epsilon}(1+|\log\epsilon|^p))$ uniformly in $\lambda$, requiring \emph{no} separation assumption between compressed and full spectra. For $G_i$, shifting $A_{i+1}$ back to $A_x$ across the finite flux width lets Cauchy--Schwarz pair $|A_x-A_x^\epsilon|$ with $r_x(a)$.

\emph{Removing the remote prefix and balancing $\epsilon$.}---Let $Z = (z-D)^{-1}$ and $Z_- = (z-D_-)^{-1}$ at height or radial excess $t\ge\epsilon$. Both have operator norm at most $t^{-1}$, while uniformly in the base point (Eqs.~(S11)--(S12)~\cite{SM})
\begin{align}
 |Z_{xy}| &\le t^{-1}\sum_{a}|P_a(x,y)|, \label{eq:Zxy}\\
 PZP - Z_- &= Z_- PD(1-P)ZP \nonumber\\
 &= PZ(1-P)DPZ_-.
\label{eq:compress}
\end{align}
Since $E_i^\epsilon(a)$ vanishes at infinity, it equals $-2\operatorname{Re}\int_\epsilon^\infty z'(t)\operatorname{tr}(Z_- - PZP)\,dt$, where $z'(t)=i$ on the line and $z'(t)=a$ on the circle. For diagonal sites farther than $c_0 n/4$ left of $i$, the full resolvent leg in~\eqref{eq:compress} and~\eqref{eq:Zxy} (interpolating estimate~1 with the deterministic bound $1$) costs $Cn^m e^{-cn}/t^2$. To compare nested boxes on the remaining near sites, cut the larger matrix at the remote ends of the smaller box (setting separating AL blocks to phases), yielding a matrix $\widehat D$ differing in boundedly many remote entries. Both $Z$ and (via~\eqref{eq:compress}) $Z_-$ decay exponentially from near sites to the remote cuts, so the resolvent identity gives an $O(n^m\epsilon^{-m}e^{-cn})$ $L^p$ difference for $E_i^\epsilon$.

In the prefix projector trace $\operatorname{tr} P p_\epsilon(a,D)$, the remote prefix is removed \emph{under the outer contraction at $i$}: replace $p_\epsilon(a,b)$ by $1_{a=b}$ up to the gap error already bounded, and note that $\sum_{x\,\mathrm{remote}}\mathbb{E}\sum_a r_i(a)r_x(a)$ is exponentially small by estimate~1. On the retained near set, the integrand $\varphi$ and its derivatives have polynomial envelopes in $n,\epsilon^{-1},1+\|D\|$. Comparing the outer spectral functional calculus between $D$ and the cut matrix $\widehat D$ via the divided-difference identity (Eq.~(S13)~\cite{SM})
\begin{equation}
 \varphi(D) - \varphi(\widehat D)
 = \sum_{a,b}\varphi[a,b]\,
   P_a(D-\widehat D)\widehat P_b
\label{eq:divdiff}
\end{equation}
places a remote bond inside $D-\widehat D$, so the first projector leg $P_a$ propagates from site $i$ to the boundary and decays exponentially by estimate~1.

Combining the on-shell and remote bounds gives total $L^p$ difference between nested boxes at most (Eq.~(S14)~\cite{SM})
\begin{equation}
 C_p n^m\bigl(\epsilon^{\delta_p}
   + \epsilon^{-m}e^{-c_p n}\bigr).
\label{eq:dyadic}
\end{equation}
Selecting $\epsilon = e^{-\kappa n}$ with $0<\kappa<c_p/(2m+2)$ and summing over dyadic boxes yields exponential convergence in every finite $L^p$, with independent exterior variables and Haar terminal phases in the comparison, and hence finite spatial covariance norm for both $\widetilde B_i$ and $G_i$.

\end{document}